\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\R}{\mathcal R}

\newcommand{\prf}[1]{\hyperref[#1]{\textnormal{Proof}}}
\allowdisplaybreaks[1]
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\newcommand{\lam}{\lambda}
\newcommand{\bin}[1]{\binom{2#1}{#1}}

\newcommand{\pR}{\Zp\langle x,t\rangle}

\title[An endpoint formula at base forty-eight]{A terminating deformation and the normalized dilation law at base forty-eight}
\hypersetup{pdftitle={A terminating deformation and the normalized dilation law at base forty-eight},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We give a proof of the three assertions in Z.-W. Sun's Conjecture~17 on binomial sums at base forty-eight. A deformation of the terminating sum of Wang and Sun converts an obstruction to endpoint division into an analytic relation between two factorial quotients and a constant. Separate choices of base-$p$ digits force all three coefficients to vanish. A boundary term in the terminating identity then recovers the Bernoulli polynomial in the prime-cube congruence. At the exceptional prime $205129$ we determine a unique lifting class of multipliers at every precision.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and statements}
Let $p>3$ be prime, $\chi=(\frac p3)$, $h=(p-1)/2$ and
\[
 A_k=\binom{4k}{2k}\binom{2k}k48^{-k},\qquad
 S(n)=\sum_{k=0}^{n-1}\frac{2k}{2k+1} A_k,\qquad
 D(n)=S(pn)-\chi S(n).
\]
The summand equals $\binom{4k}{2k+1}\binom{2k}k48^{-k}$, including at $k=0$. We use $v_p(p)=1$, and congruences after division by a nonunit express a valuation bound on the difference in $\mathbb Q_p$. Define $B_m(z)$ by the series $we^{zw}/(e^w-1)=\sum_{m\ge0} B_m(z)w^m/m!$.

Sun first conjectured the divisibility $p^2\mid S(p)$ in \cite[Conjecture~5.14(i)]{euler}. Wang and Sun proved it in \cite[Theorem~1.1]{wang}. The prime-cube refinement and reciprocal sum appear in \cite[(1.24) and (1.25)]{special} and \cite[Remark~1.1]{wang}. Our statements address Conjecture~17 in \cite[pp.~14--15]{sun}, including the normalized affine law for arbitrary multipliers.

\begin{introtheorem}[Exact endpoint]\label{A}
There exists a restricted power series $Q_0(X)\in p^2\Zp\langle X\rangle$ such that for every $n\ge1$,
\[
 D(n)=n^2 A_n Q_0(n).
\]
Modulo $p^4$, $Q_0$ is affine with slope divisible by $p^3$. In particular, for some $a_p\in\Zp$ independent of $n$,
\[
 \frac{D(n)}{(pn)^2A_n}
 \equiv\frac{4S(p)}{p^2}+(n-1)pa_p\pmod{p^2}.
 \tag*{\prf{proofA}}
\]
\end{introtheorem}
\begin{introcorollary}[Reciprocal sum]\label{B}
One has
\[
 p^2\sum_{j=1}^{p-1}\frac1{j(2j-1)A_j}
 \equiv4\chi+4p\pmod{p^2}.
 \tag*{\prf{proofB}}
\]
\end{introcorollary}
\begin{introtheorem}[Bernoulli term]\label{C}
One has
\[
 S(p)\equiv\frac5{12}p^2 B_{p-2}(1/3)\pmod{p^3}.
 \tag*{\prf{proofC}}
\]
\end{introtheorem}
In particular $(pn)^{-2}D(n)/A_n$ reduces to $\frac53 B_{p-2}(1/3)$ modulo $p$ for every $n$. The proof gives this precision for the quotient itself, including arbitrarily large valuations of $n^2 A_n$.

\section{Proof strategy and dependencies}
The infinite series in \cite[Remark~17, (2.10)]{sun} is outside our assertions. We use the terminating identity \cite[Lemma~2.2]{wang} with an extra lower endpoint. Its two companion moments are evaluated by cubic inversion. Adapting the endpoint method of \cite[\S3]{transfer}, we perform division over two variables. The possible affine remainder yields a relation among the moments. A digit argument rules out such a relation even at primes $p\equiv1\bmod3$. This avoids any Frobenius comparison. A specialization of the two-variable endpoint then gives the correction to the earlier divisibility theorem. Our proof of the full central sum at $1/3$ uses the interpolation argument of the companion manuscript \cite{comp}, reproduced at the required precision.

\begin{center}
\begin{tikzpicture}[box/.style={draw,rounded corners,align=center,text width=3.8cm,minimum height=10mm,font=\small},top/.style={box,thick,fill=black!6},arr/.style={-{Stealth[length=1.8mm]}}]
\node[box,draw=citeblue,dashed] (w) at (-4.6,0){Wang and Sun\\\cite[Lemma 2.2]{wang}};
\node[box] (m) at (0,0){Cubic inversion\\and digit separation};
\node[box] (q) at (4.6,0){Block interpolation\\and pole removal};
\node[box] (t) at (-4.6,-1.65){Boundary term};
\node[top] (a) at (0,-1.65){Theorem~\ref{A}};
\node[top] (b) at (4.6,-1.65){Corollary~\ref{B}};
\node[top] (c) at (-4.6,-3.3){Theorem~\ref{C}};
\node[box] (h) at (0,-3.3){Half central sum};
\draw[arr,dashed,citeblue](w)--(t);\draw[arr](t)--(a);\draw[arr](m)--(a);\draw[arr](q)--(a);\draw[arr](a)--(b);\draw[arr](t)--(c);\draw[arr](a)--(c);\draw[arr](h)--(c);
\end{tikzpicture}

\small Dashed lines mark the source identity. Thin boxes are steps proved here. Shaded boxes denote the conclusions.
\end{center}

\section{Three terminating sums}
For an odd positive integer $t=2l+1$ write
\[
 u_t=(1-t)/4,\qquad v_t=(3-t)/4,\qquad \lam=4/3,
 \qquad g_t(j)=\frac{t-j}{j+(1+t)/2}.
\]
For $0\le j\le\lfloor l/2\rfloor$ put
\[
 A_j(t)=\lam^j\frac{(u_t)_j(v_t)_j}{(1-t)_j\,j!},\qquad
 W(t)=\frac{3^l}{\bin{l}},\qquad
 b_l(j)=\frac{A_j(t)}{W(t)}
 =\frac{(-1)^j(2l-j)!}{(l-2j)!\,j!\,l!\,3^{l+j}}.
\]
The rising factorial has $(a)_0=1$. At $t=0$ the rational formulas instead give $A_j(0)=A_j$ and $g_0(j)=-2j/(2j+1)$. We set $b_l(j)=0$ when $j>\lfloor l/2\rfloor$.

\begin{lemma}[A boundary version of the terminating identity]\label{boundary}
For every integer $0\le b\le l/2$ one has
\[
 \sum_{j=b}^{\lfloor l/2\rfloor}b_l(j) g_{2l+1}(j)
 = \sum_{k=0}^{l-2b}\frac{3b}{3b+k}b_{2b+k}(b),
\]
where the fraction at $k=0$ is one, even for $b=0$. In particular the complete sum is one.
\end{lemma}
\begin{proof}
The complete case is \cite[Lemma~2.2]{wang}. To keep the boundary, put $Z_l(j)=b_l(j)g_{2l+1}(j)$ and $U_l(j)=3j b_l(j)/(l+j)$ for $l\ge1$. Then
\[
 Z_l(j)-Z_{l-1}(j)=U_l(j)-U_l(j+1).
\]
Indeed, for $2j\le l$ divide by $b_l(j)$ and use
\[
 \frac{b_{l-1}(j)}{b_l(j)}=\frac{3l(l-2j)}{(2l-j)(2l-1-j)},\qquad
 \frac{b_l(j+1)}{b_l(j)}=
 -\frac{(l-2j)(l-2j-1)}{3(j+1)(2l-j)}.
\]
For $l=1,j=0$ these formulas also hold. Outside the support all terms vanish. Summing over $j\ge b$ gives the boundary $U_l(b)$. Starting at $l=2b$, the single summand has $g_{4b+1}(b)=1$. Summing the increments proves the assertion.
\end{proof}

\begin{lemma}[Companion moments]\label{mom}
Put $U_l^*=(2/3)_l/l!$ and $V_l^*=(1/3)_l/l!$. Then
\[
 \sum_j b_l(j)=U_l^*,\qquad
 \sum_j j b_l(j)=-(l+1)U_l^*+(3l+1)V_l^* .
\]
\end{lemma}
\begin{proof}
The coefficients of $[X^l](1-X+X^2/3)^{-l-1}$ are $3^l b_l(j)$ when sorted by the number $j$ of quadratic terms in the binomial expansion. With
\[
 z=X-X^2+X^3/3,\quad X(z)=1-(1-3z)^{1/3},
\]
the coefficient is $[z^l]X'(z)$ by formal substitution in the residue of $z^{-l-1}dX$. This substitution preserves residues since every Laurent monomial other than the simple pole has a primitive and $z/X$ is a unit. Now $X'(z)=(1-3z)^{-2/3}$, proving the first formula.

Mark the quadratic term by a variable and differentiate at one. The weighted coefficient is
\[
 -\frac{l+1}{3}[X^l] X^2(1-X+X^2/3)^{-l-2}
 =-\frac{l+1}{3}[z^{l+1}] X(z)^3 X'(z).
\]
Writing $w=1-3z$, the final product is $w^{-2/3}-3w^{-1/3}+3-w^{1/3}$. Expansion and division by $3^l$ give the second formula.
\end{proof}

\begin{lemma}[Separation by digits]\label{ind}
Let $c(t),d(t),e(t)$ be restricted series over $\mathbb Q_p$, meaning that their coefficients tend to zero. Suppose that for all $t=2l+1$ with $l\ge0$,
\[
 c(t)U_l^*+d(t)V_l^*=e(t).
\]
Then all three series vanish.
\end{lemma}
\begin{proof}
For $a=1/3,2/3$ let $r_j(a)$ be the least nonnegative residue of $-a$ modulo $p^j$. Counting factors in the rising factorial and in $l!$ gives
\[
 v_p((a)_l/l!)=\sum_{j\ge1}\boldsymbol{1}_{\,l\bmod p^j>r_j(a)}.
\]
The two thresholds are $\lfloor p^j/3\rfloor,\lfloor2p^j/3\rfloor$ in some order. In fact, if $a=b/3$ then $3r_j(a)=sp^j-b$ with $s=1$ or $2$ chosen to make the numerator divisible by three.

Fix $l_0\ge0$. For $N$ large add to $l_0$ the digit $p-1$ at every position $N,\ldots,2N-1$ in base $p$, indexing from zero. At each $N<j\le2N$ the residue exceeds both thresholds, so both moments tend to zero while $l\to l_0$ in $\Zp$. This gives $e(2l_0+1)=0$.

Next set the digit at position $j-1$, $N<j\le2N$, to $h$ when $r_j(1/3)$ is the lower threshold and to zero otherwise. A highest digit $h$ puts the residue strictly above the lower threshold and at most the upper one, since
$1/3<h/p<(h+1)/p<2/3$. A zero digit puts it below the lower threshold. The first alternative occurs for at least $\lfloor N/2\rfloor$ of the positions, since $p^j\equiv1\bmod3$ at all even $j$. Thus $V_l^*\to0$ while $v_p(U_l^*)$ stays bounded. Indeed, indices $j\le N$ give at most the contribution for $l_0$, and $j>2N$ give zero. Division by $U_l^*$ shows that $c(2l_0+1)=0$, and then $d(2l_0+1)=0$ because $V_{l_0}^*\ne0$. The odd positive arguments are dense in $\Zp$. A restricted series zero there is identically zero by examining its lowest nonzero term at powers of $p$ tending to zero.
\end{proof}

\section{An integral transfer with two parameters}
Let $\R=\pR$ be the ring of power series in $x,t$ with integral coefficients tending to zero as the total degree increases. Degree bounds modulo powers of $p$ refer to total degree after coefficientwise reduction.
For $0\le i<p$ write
\[
 B_i(x,t)=\lam^i\prod_{j=0}^{i-1}
 \frac{(px+u_{pt}+j)(px+v_{pt}+j)}
 {(px+1-pt+j)(px+1+j)}.
\]
The denominators are units in $\R$. Define the unit block
\[
 V(z,t)=\lam^{p-1}
 \frac{\displaystyle\prod_{a\in\{1/4,3/4\}}
 \prod_{\substack{0\le j<p\\ a+j\not\equiv0\ (p)}}
 (a+j+p(z-t/4))}
 {\displaystyle\prod_{j=1}^{p-1}(j+p(z-t))(j+pz)}.
\]
It reduces to one modulo $p$ since each product of nonzero residues ranges over $\Fp^\times$. For integers $t=2l+1>0$ and $0\le m\le l/2$,
\begin{equation}\label{block}
 \frac{A_{pm}(pt)}{A_m(t)}=\prod_{b=0}^{m-1}V(b,t).
\end{equation}
Indeed the removed numerator factors in block $b$ are precisely $p(b+u_t),p(b+v_t)$ in some order. This follows by choosing the two indices at which $4j+1$ or $4j+3$ equals $p$ or $3p$. The removed denominator factors are $p(b+1-t)$ and $p(b+1)$. The ratio of these factors times $\lam$ is the next-step quotient of $A_b(t)$.

\begin{lemma}\label{inter}
There is a series $\Phi\in1+p\R$ interpolating the product in \eqref{block}, with $\Phi(0,t)=1$ and $\Phi(x+1,t)=V(x,t)\Phi(x,t)$. For $1\le r\le4$,
\[
 \deg(\Phi\bmod p^r)<r.
\]
Also, for $P(z)=\prod_{j=1}^{p-1}(1+pz/j)$ there is a restricted series $F\in1+p^3\Zp\langle z\rangle$ with
\[
 F(0)=1,\quad F(z+1)=P(z)F(z),\qquad F(-z)F(z)=1.
\]
\end{lemma}
\begin{proof}
In $\log V$ expand each unit factor after removing its constant term, and use $\log V(0,0)$ for the constant. Replace $z^k$ by $\Pi_k(x)$, the polynomial equal to $\sum_{b=0}^{m-1}b^k$ at $x=m$, using $0^0=1$. This sums the logarithm over all blocks. The denominators in $\Pi_k$ divide $\operatorname{lcm}(1,\ldots,k+1)$ by writing $z^k$ in the integral falling factorial basis and summing by finite differences.

A term from the homogeneous part of degree $s\ge1$ has after summation degree at most $s+1$ and coefficient valuations at least
\[
 s-v_p(s)-\lfloor\log_p(s+1)\rfloor .
\]
For $s=1,2,3$ this improves by one since the sum of the inverse $s$th powers in each of the four residue systems vanishes modulo $p$. For $s=4$ the only issue is $p=5$, and only the pure $z^4$ coefficient can lose a power of five. The two numerator and two denominator sums of inverse fourth powers coincide modulo five, so that coefficient gains the required power. For $s=5$ at five the inverse fifth powers again sum to zero. For $s\ge6$ the lower bound is at least $s-2\lfloor\log_5(s+1)\rfloor\ge4$ and tends to infinity. The constant part sums to $x\log V(0,0)\in p\R$.

Exponentiate the resulting series. The $j$th term has valuation at least $j-v_p(j!)$, tending to infinity and at least four for $j\ge4$. The first three factorials are units, so multiplication preserves the required degree bounds. The product identities hold by construction at integers and hence everywhere by density in each variable.

For $F$ apply the same process to $\log P$ with no constant term. Now $\sum_{j=1}^{p-1}j^{-1}\equiv0\bmod p^2$ since pairing $j,p-j$ reduces the assertion to $\sum j^{-2}\equiv0\bmod p$. Thus the $s=1$ term has valuation at least three. The remaining terms also do, even the $s=4$ term at five. Finally $P(-1-z)=P(z)$, so multiplication at negative integers and continuity give $F(-z)F(z)=1$.
\end{proof}

\subsection{Removing the exceptional denominator}
Define the rational block expression
\[
 \mathcal U(x,t)=\Phi(x,t)\sum_{i=0}^{p-1}B_i(x,t)g_{pt}(px+i).
\]
Only $i=h$ has a denominator not invertible in $\R$. Set $x_0=-(1+t)/2$ and
\[
 Y(x,t)=\Phi(x,t)B_h(x,t)/p,\qquad
 \Lambda(t)=\frac{1+3pt}{1+3t}Y(x_0,t).
\]
\begin{lemma}\label{regular}
The series $\Lambda$ is integral and restricted. The difference
\[
 E(x,t)=\mathcal U(x,t)-\Lambda(t)g_t(x)
\]
belongs to $\R$. For $1\le r\le4$, both $E$ and $\Lambda$ have degree less than $r$ modulo $p^r$.
\end{lemma}
\begin{proof}
In $B_h$ the only numerator factor divisible by $p$ is $p(x+(1-t)/4)$. Thus $Y=(x+(1-t)/4)Y_1$ with $\deg(Y_1\bmod p^r)<r$, by Lemma~\ref{inter} and the geometric series for the unit inverses. At $x=x_0$ the extracted linear factor equals $-(1+3t)/4$, cancelling the denominator of $\Lambda$. Since $g_t(x)=-1+(1+3t)/(2x+1+t)$, the exceptional term together with the subtracted term is
\[
 -pY(x,t)+\Lambda(t)
 +(1+3pt)\frac{Y(x,t)-Y(x_0,t)}{2x+1+t}.
\]
Dividing the difference of monomials removes at least one total degree and preserves integrality. This proves the bounds for these terms. For $i\ne h$ the original denominators are units and each nonconstant linear term in the factors has a factor $p$. This completes the proof.
\end{proof}

\section{Exact division and the affine law}
For $Q\in\R$ put
\[
 K_tQ=x(x-t)Q(x,t)-\lam(x+u_t)(x+v_t)Q(x+1,t).
\]
There is a unique decomposition
\[
 E=K_tQ+c(t)+x d(t)
\]
with $Q\in\R$ and $c,d\in\Zp\langle t\rangle$. Indeed $K_tx^j$ has leading $x$-coefficient $1-\lam=-1/3$ in degree $j+2$. Descending division in $x$ works modulo every $p^r$ and the quotients and remainders are compatible. Moreover $K_t$ increases total degree by at most two, and the replacement of any monomial $t^i x^j$, $j\ge2$, uses a quotient of degree $i+j-2$. By Lemma~\ref{regular},
\begin{equation}\label{Q}
 Q\in p^2\R,\qquad Q\bmod p^3\text{ is constant},\qquad
 Q\bmod p^4\text{ has total degree at most one}.
\end{equation}

\begin{lemma}\label{remove}
One has $c=d=0$ and $\Lambda(t)=W(pt)/W(t)$ at all odd positive integers $t$.
\end{lemma}
\begin{proof}
Let $t=2l+1$, $m=\lfloor l/2\rfloor$. In the sum of $A_j(t)K_tQ(j,t)$ over $0\le j\le m$, the adjacent terms cancel by the factorial ratio. The lower factor $j(j-t)$ is zero at $j=0$, and $(m+u_t)(m+v_t)=0$. At the upper scale $pt=2(pl+h)+1$, the last index is $\lfloor(pl+h)/2\rfloor$, whose quotient by $p$ rounded down is $m$. This follows by writing $l=2m$ or $2m+1$. In the last block every digit beyond this last index contributes zero by the vanishing numerator. The denominators in the digit formulas are nonzero, including in this final block. Consequently \eqref{block} and Lemma~\ref{boundary} give
\[
 \sum_{j=0}^{m} A_j(t)E(j,t)=W(pt)-\Lambda(t)W(t).
\]
On dividing by $W(t)$ and applying Lemma~\ref{mom} we obtain
\begin{equation}\label{relation}
 (c(t)-(l+1)d(t))U_l^*+(3l+1)d(t)V_l^*
 =W(pt)/W(t)-\Lambda(t).
\end{equation}

It remains to see that the right side is a restricted series. Put $D_h(z)=\prod_{a=1}^h(pz+a)$ and $\eta=3^{p-1}$. Removal of multiples of $p$ from the factorials in $\binom{2pl+2h}{pl+h}$ gives
\begin{equation}\label{W}
 \frac{W(pt)}{W(t)}
 =3^h\eta^l\frac{D_h(l)^2}{(p-1)!}
 \frac{F(l)^2}{F(2l+1)} .
\end{equation}
Here $\eta^l=\exp(l\log\eta)$ is restricted since $\eta\in1+p\Zp$. The variable $l=(t-1)/2$ is integral. Lemma~\ref{ind} now applies to \eqref{relation}. The two coefficients vanish, whence $d=c=0$ since $3l+1$ is a nonzero polynomial. The last assertion follows as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]\phantomsection\label{proofA}
Equation~\eqref{W} gives $\Lambda(t)$ on the dense set of odd positive arguments. Evaluate at $t=0$, so $l=-1/2$. By Lemma~\ref{inter}, $F(-1/2)^2=1/P(-1/2)$. Also
\[
 (p-1)!P(-1/2)=(-1)^hD_h(-1/2)^2,\qquad
 3^h\eta^{-1/2}=\left(\frac3p\right).
\]
The second identity holds because its left side squares to one and reduces to $3^h$ modulo $p$. Therefore $\Lambda(0)=(-1)^h(3/p)=\chi$ by quadratic reciprocity.

The grouping \eqref{block} at $t=0$ holds for all nonnegative $m$ by the same product cancellation with no terminating upper parameter. As $g_0(j)=-2j/(2j+1)$,
\[
 -D(n)=\sum_{j=0}^{n-1}A_j E(j,0)
 =-n^2 A_n Q(n,0).
\]
The last equality again follows by adjacent cancellation. Thus $Q_0(X)=Q(X,0)$. The bounds in \eqref{Q} give the affine law on taking $a_p$ to be the linear coefficient of $Q_0$ divided by $p^3$, since $A_1=1/4$ and $S(1)=0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{B}]\phantomsection\label{proofB}
Reflection of the unit products gives $V(-1,0)=V(0,0)$, since the numerator parameters are complementary and each denominator runs through $1,\ldots,p-1$ up to sign. Hence
$\Phi(-1,0)=1/\Phi(1,0)=1/(4A_p)$. Reversing the $p-j$ factors in the digit product gives
\[
 B_{p-j}(-1,0)=\frac{p^2 A_p}{j^2 A_j}\qquad(1\le j\le p).
\]
Each reversed numerator contributes $(-1)^{p-j}(a)_p/(a)_j$ for the complementary parameter $a$. The denominator is $((p-1)!/(j-1)!)^2$. Using $g_0(-j)=-2j/(2j-1)$ gives
\[
 E(-1,0)=-\frac{p^2}{2}\sum_{j=1}^{p}
 \frac1{j(2j-1)A_j}+2\chi.
\]
By \eqref{Q} and Lemma~\ref{remove}, $E(-1,0)\equiv0\bmod p^2$. Removing the last summand and using $A_p\equiv A_1=1/4\bmod p$ proves the corollary.
\end{proof}

\section{Recovering one more digit from the boundary}
The deformation above supplies the value of $Q$ modulo $p^3$ from a derivative in a second direction. Put
\[
 H_b=\sum_{k=1}^b\frac{\bin{k}}{k3^k}.
\]
\begin{lemma}\label{short}
For every $p>3$,
\[
 4 S(p)\equiv -3\chi\bigl(p H_h-\log\eta\bigr)\pmod{p^3}.
\]
\end{lemma}
\begin{proof}
Restrict to $t=4x+1$, initially with $x$ a nonnegative integer. Then $x+u_t=0$, $g_t(x)=1$, and
\[
 E(x,4x+1)=-x(3x+1)Q(x,4x+1).
\]
Put $b=px$, $l'=2b+h$, so that $pt=2l'+1$. In $\mathcal U(x,t)$ only the digits $0\le i\le\lfloor h/2\rfloor$ survive since the initial parameter $px+u_{pt}=(1-p)/4$. For $k\ge0$ set
\[
 R_k(b)=\frac{(3b+1)_{2k}}{(2b+1)_k\, k!\,3^k}
       =\frac{b_{2b+k}(b)}{b_{2b}(b)},\qquad
 J_h(b)=1+\sum_{k=1}^h\frac{3b}{3b+k}R_k(b).
\]
By \eqref{block} the sum in $\mathcal U(x,t)$ is the tail beginning at $b$ of the upper terminating sum, divided by $A_x(t)$. Applying Lemma~\ref{boundary} gives
\[
 \mathcal U(x,t)=I(x)J_h(px),\qquad
 I(x)=\frac{W(pt)b_{2px}(px)}{A_x(4x+1)}.
\]
Since $\Lambda(t)=W(pt)/W(t)$, cancellation of the two boundary factors gives
\begin{align}
 \frac{\Lambda(4x+1)}{I(x)}
 &=\frac{b_{2x}(x)}{b_{2px}(px)}
 =\eta^{3x}\frac{\binom{3x}x}{\binom{3px}{px}}\nonumber\\
 &=\eta^{3x}\frac{F(2x)F(x)}{F(3x)}=:J(x).
 \label{J}
\end{align}
Here $b_{2x}(x)=(-1)^x\binom{3x}x3^{-3x}$ and the last equality removes the multiples of $p$. The function $J$ is a restricted unit and $J(0)=1$. Thus $I$ extends to the restricted function $\Lambda(4x+1)/J(x)$ and $I(0)=W(p)\equiv\chi\bmod p$ by \eqref{W} or Lemma~\ref{regular}. The finite sums in $J_h(px)$ also extend since all factors inverted there are units.

By density we have the identity of series
\[
 -x(3x+1)Q(x,4x+1)= I(x)(J_h(px)-J(x)).
\]
Differentiate at zero. Both terms in parentheses have constant one. The derivative of the first is $3p H_h$ since $R_k(0)=\bin{k}/3^k$. The derivative of the second is $3\log\eta$ since the three coefficients $2,1,-3$ cancel the logarithmic derivative of $F$. Hence
\[
 -Q(0,1)=3I(0)(p H_h-\log\eta).
\]
The left side belongs to $p^2\Zp$ and $I(0)$ is a unit. Thus we may replace $I(0)$ by $\chi$ modulo $p^3$ in this product. Finally \eqref{Q} gives $Q(0,1)\equiv Q(1,0)=4S(p)\bmod p^3$.
\end{proof}

\section{Full and half central sums}
\begin{lemma}\label{full}
We have $p H_{p-1}\equiv\log\eta\bmod p^3$.
\end{lemma}
\begin{proof}
Write
\[
 T(z)=\frac12\sum_{k=1}^{p-1}\frac{\bin{k}}k z^k,\quad
 C(w)=\binom{w-1}{p-1},\quad
 D_*(w)=\sum_{\substack{1\le k<p\\ k\equiv p\bmod3}}(-1)^k\binom wk .
\]
We first establish the exact identity
\begin{equation}\label{interpolation}
 T(1/3)=-\eta^{-1}(D_*'(2p)-C'(2p)).
\end{equation}
Put $y=1-x$ and $P_a(X)=\sum_{j=0}^{p-1}(a)_j X^j/j!$. Then
\[
 T(xy)=\left.\partial_a\bigl(y^pP_a(x)+x^pP_a(y)\bigr)\right|_{a=p}.
\]
Indeed, at $x=0$ both polynomials equal $-\log(1-x)$ through degree $p-1$. For the left side this follows by differentiation of the infinite series using $(1-4xy)^{-1/2}=1/(1-2x)$. For the right side use the binomial series. Symmetry gives equality through degree $p-1$ at $y=0$, which suffices by the degree bound $2p-1$.

Set $x=-z/(1-z)$ and $y=1/(1-z)$. The polynomial
\[
 (1-z)^pP_a(-z/(1-z))
 =\sum_{k=0}^{p-1}(-1)^k\binom{p+a}{k}z^k-C(p+a)z^p
\]
has the indicated coefficients below degree $p$ by expanding $(1-z)^{p+a}$. Its value at one is zero, giving the last term by Pascal's identity. Call the coefficients of its derivative at $a=p$ the numbers $c_k$. As inversion of $z$ exchanges $x$ and $y$,
\[
 T(-z/(1-z)^2)=\frac{\sum_{k=0}^p c_k(z^k+z^{2p-k})}{(1-z)^{2p}} .
\]
At a primitive cube root $z$ we have $(1-z)^2=-3z$ and $z^{k-p}+z^{p-k}=3\boldsymbol1_{k\equiv p\bmod3}-1$. Now $\sum c_k=0$ gives \eqref{interpolation}.

Put $q=1-D_*(p)$. The cubic root filter in the full alternating sums at $N=p,2p$ gives
\[
 D_*(p)-1=\tfrac23\operatorname{Re}(z^{-p}(1-z)^p),\qquad
 2D_*(2p)-2C(2p)=\tfrac23\operatorname{Re}(z^{-p}(1-z)^{2p}).
\]
At $2p$ we used reflection of the weights about $p$. With $z=e^{2\pi i/3}$ the argument of $z^{-p}(1-z)^p$ is $-5p\pi/6$ modulo $2\pi$, whose squared cosine is $3/4$. Thus $q^2=3^{p-1}=\eta$ and $D_*(2p)=C(2p)-q^2$. The interior binomial coefficients at $p$ give $q\equiv1\bmod p$.

From $C(2p)=\prod_{j=1}^{p-1}(1+p/j)$ one has $C(2p)\equiv1\bmod p^3$ and $C'(2p)\equiv0\bmod p^2$ by the inverse first and second power sums used in Lemma~\ref{inter}. Quadratic interpolation with $D_*(0)=0$ gives
\[
 2pD_*'(2p)\equiv 3D_*(2p)-4D_*(p)\pmod{p^3},
\]
as the identity is exact on linear and quadratic monomials and all higher coefficients are integral. Putting $v=q-1$ in \eqref{interpolation} now gives
\[
 p H_{p-1}\equiv \frac{2v+3v^2}{(1+v)^2}
 \equiv2v-v^2\equiv2\log q=\log\eta\pmod{p^3}.
\]
\end{proof}

\begin{lemma}\label{tail}
We have
\[
 H_{p-1}-H_h\equiv\frac{5\chi p}{9} B_{p-2}(1/3)\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
For $1\le j\le h$,
\[
 \binom{2p-2j}{p-j}\equiv-\frac{2p}{j\bin{j}}\pmod{p^2}.
\]
Indeed, $(2p-2j)!/p\equiv -(p-2j)!\bmod p$, and Wilson's theorem gives $(p-2j)!\equiv 1/(2j-1)!$ and $(p-j)!\equiv(-1)^j/(j-1)!$. Reversal yields
\[
 H_{p-1}-H_h\equiv \frac{2p}{3}L(3)\pmod{p^2},
 \qquad L(X)=\sum_{j=1}^h\frac{X^j}{j^2\bin{j}} .
\]
We evaluate $L(3)$ in $\Fp$. Set $X=2-z-z^{-1}$ and $\theta=z\,d/dz$. Then $(\theta X)^2=X(X-4)$ and $\theta^2 X=X-2$, so
\[
 \theta^2 X^j=j^2X^j-2j(2j-1)X^{j-1}.
\]
Successive terms cancel to give $\theta^2 L(X)=X^h/\bin{h}-1$. Since $X=-(1-z)^2/z$ and $\binom{p-1}{k}\equiv(-1)^k\bmod p$, this is $\sum_{i=-h}^{h}z^i-1$ modulo $p$. The exponents have absolute value less than $p$, and $L(0)=0$ at $z=1$. Thus
\[
 L(2-z-z^{-1})=\sum_{j=1}^h\frac{z^j+z^{-j}-2}{j^2}\quad\text{in }\Fp[z,z^{-1}].
\]
Take a primitive cube root of unity in $\overline{\Fp}$ and use $\sum_{j=1}^h j^{-2}=0$. We obtain
\[
 L(3)=\frac13\sum_{j=1}^{\lfloor p/6\rfloor} j^{-2}.
\]
For $r=\lfloor p/3\rfloor$ and $s=\lfloor p/6\rfloor$, splitting $1\le i\le r$ according to parity and reflecting the odd indices by $i=p-2j$ gives
\[
 4\sum_{i=1}^r i^{-2}
 =\sum_{j=1}^s j^{-2}+\sum_{j=r+1}^{h} j^{-2}
 =\sum_{j=1}^s j^{-2}-\sum_{j=1}^r j^{-2}\quad\text{in }\Fp.
\]
By Fermat's theorem and the Bernoulli difference identity,
\[
 \sum_{j=1}^r j^{-2}
 \equiv\frac{B_{p-2}(r+1)-B_{p-2}(0)}{p-2}
 \equiv\frac{\chi}{2}B_{p-2}(1/3)\pmod p.
\]
Here $r+1$ reduces to $2/3$ or $1/3$ according as $\chi=1$ or $-1$, and $B_{p-2}(1-z)=-B_{p-2}(z)$, $B_{p-2}(0)=0$. These identities follow from the generating series and the coefficients through degree $p-2$ are integral at $p$ by the Bernoulli recurrence. Substitution proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}]\phantomsection\label{proofC}
Lemmas~\ref{short} and~\ref{full} give
$4S(p)\equiv3\chi p(H_{p-1}-H_h)\bmod p^3$. The conclusion follows from Lemma~\ref{tail} since $\chi^2=1$.
\end{proof}

\subsection*{Exact valuations in the inert class}
For $p\equiv5\bmod6$ put $e_p=9(1-p^2)F_2(-2/3)$, where $F_2$ is the continuous extension of $\sum_{1\le i\le n,\,p\nmid i}1/i^2$ to $\Zp$. We use this expression for $p>5$ only. To see continuity, a complete interval of $p^d$ consecutive integers contributes zero modulo $p^d$ since multiplication by two permutes unit residues and $4-1$ is a unit. Hence values at congruent integers agree modulo $p^d$. In particular $e_p\equiv9\sum_{i=1}^{\lfloor p/3\rfloor}i^{-2}\bmod p$.
By Lemma~\ref{tail} and Theorems~\ref{A} and~\ref{C},
\[
 \frac{D(n)}{(pn)^2 A_n}\equiv-\frac{10}{27}e_p\pmod p .
\]
Thus for any one such prime this quotient is a unit for one positive multiplier if and only if it is a unit for every positive multiplier, equivalently if $p\nmid e_p$. At each prime with this property,
\[
 v_p(D(n))=2+2v_p(n)+v_p(A_n)\qquad(n\ge1).
\]
At five the numerator contains a factor of five, so the same implication need not hold there. The comparison reduces a search for strict inequality in the inert class to one harmonic residue per prime.

\subsection*{A unique lifting class at the exceptional split prime}
In \cite[Remark~17]{sun}, Sun singles out the prime $p=205129$ with $B_{p-2}(1/3)\equiv0\bmod p$. The affine law determines all multiplier valuations there. This example is separate from the inert unit question, since $p\equiv1\bmod3$.

\begin{lemma}\label{exceptional}
At $p=205129$ there is a unique $\alpha\in\Zp$ such that $Q_0(\alpha)=0$. It satisfies $\alpha\equiv73271\bmod p$, and for every positive integer $n$,
\[
 v_p(D(n))=3+2v_p(n)+v_p(A_n)+v_p(n-\alpha).
\]
In particular for every $d\ge1$ there is exactly one residue class of multipliers modulo $p^d$ gaining at least $d$ additional powers.
\end{lemma}
\begin{proof}
For transparency we give the two finite inputs, both reduced to $[0,p^4)$:
\[
 S(p)=126588096434030530874,\qquad
 S(2p)=1336423949076379165989\qquad\text{modulo }p^4 .
\]
To compute them, start at $A_0=1$ and multiply by
$(4k+1)(4k+3)/(12(k+1)^2)$ to obtain $A_{k+1}$. Track separately the power of $p$ in every numerator and denominator and multiply their unit parts modulo $p^4$. For the term $2kA_k/(2k+1)$ remove the powers from $2k+1$ before inversion. Its divisibility is guaranteed by the binomial formula for the summand. The exact algorithm and a second calculation from $(4k)!/((2k)!(k!)^2 48^k)$ are implemented in \texttt{exceptional.py}.

Now $S(1)=0$, $S(2)=1/6$, $A_1=1/4$, $A_2=35/192$. Substituting in Theorem~\ref{A} gives $Q_0(1)/p^3\equiv58664$ and $Q_0(2)/p^3\equiv13074\bmod p$. By \eqref{Q} the first evaluation implies coefficientwise divisibility of $Q_0$ by $p^3$. The second then gives
\[
 p^{-3}Q_0(X)=58664+159539(X-1)+pR(X),\qquad
 R\in\Zp\langle X\rangle .
\]
The slope is a unit. Solving for $X$ by moving $pR(X)$ to the other side gives a contraction of $\Zp$, since every integral restricted series is $1$-Lipschitz by factoring differences. The unique zero has the stated residue. Differences of the displayed function preserve valuations by the same factorization. Compare $n$ to the zero and use Theorem~\ref{A}. Finally $S(pn)>S(n)$ over the reals, so the zero cannot itself be a positive integer.
\end{proof}

\section{Code and reproducibility}
The reference archive for the six manuscripts contains the programs and records for this work; see the reproducibility supplement at Zenodo~\cite{zenodo2026}.

For the additional example in Lemma~\ref{exceptional} run \texttt{python3 exceptional.py} and compare with \texttt{exceptional.txt}. It checks primality by trial division, verifies the vanishing harmonic residue and computes both sums by two independent methods. Only this example uses these two finite inputs.

Theorems~\ref{A}, \ref{C} and Corollary~\ref{B} have symbolic proofs. Run \texttt{python3 verify17.py} with Python 3.10 or later and assertions enabled. The script checks the terminating sums, the lower-endpoint identity, the unit blocks and the moment valuations by exact rational arithmetic. It also checks the affine law with nonunit multipliers, the reciprocal sum, the Bernoulli correction and the intermediate central sums. The tests include 961 lower endpoints through $l=60$, 343 unit blocks, 2928 valuations, the prime evaluations at all 24 primes from 5 to 101, and 160 multiplier pairs. These tests are independent consistency checks.

\subsection*{Provenance statement}
ChatGPT and OpenAI Codex assisted with mathematical exploration, the development
of the arguments, drafting, restructuring and computational checks. This
manuscript is intended for author and independent review. No formal
verification or independent human validation is claimed.

\end{document}